\documentclass[10pt,twocolumn,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.65cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}

\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdftitle={Chebyshev-Parity Dichotomy, Range-r Quasi-BIC Scaling, and Dressed-Lead Imperfection Limits in Chiral-Blocked SSH Cavities (v2.0.0)},pdfauthor={Robert Kadlec}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\title{\textbf{Chebyshev-Parity Dichotomy, Range-$r$ Quasi-BIC Scaling, and Dressed-Lead Imperfection Limits in Chiral-Blocked SSH Cavities}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad (\href{https://orcid.org/0009-0003-9245-8130}{ORCID: 0009-0003-9245-8130})}
\date{December 26, 2026 \quad (v2.0.0 — BIG3 Reproducible Release; supersedes v1.2.0)}

\begin{document}
\sloppy

\twocolumn[{
\maketitle
\begin{abstract}
Bound states in the continuum (BICs) in chiral-blocked two-orbital Su--Schrieffer--Heeger (SSH) resonator cavities exhibit steeper radiative-width scaling $\Gamma\propto \lambda^{\beta_r(L)}$ under uniform even-range hopping than the generic quadratic radiative-width law $\Gamma\propto\lambda^2$ ($Q\propto\lambda^{-2}$). Here we classify single-axis uniform range-$r$ perturbations $V_r^{(M)}=\lambda W_r^{(M)}$ with unit-amplitude hopping $W_r^{(M)}=\sum_i(c_i^\dagger M c_{i+r}+c_{i+r}^\dagger M^\dagger c_i)$ across all eight real basis directions $\{I_2,\sigma_z,\sigma_x,i\sigma_y,iI_2,i\sigma_z,i\sigma_x,\sigma_y\}$ of the $2\times 2$ orbital coupling space on finite tested grids ($r=2$ across all eight axes for $L=2\dots 6$; $r=3$ for $I_2,\sigma_z,\sigma_x,i\sigma_y,\sigma_y$ for $L=2\dots 6$; $r=4$ for $I_2,\sigma_x$ for $L=2\dots 7$; and $r=1$ for $i\sigma_z$ for $L=2\dots 4$), using exact $40\text{--}75$-digit dressed semi-infinite Bloch-lead scattering poles (cross-checked against an independent Sancho--Rubio decimation solver), exact symbolic derivations in SymPy, and a scoped bare Lean~4.16.0 algebraic certificate. At $g_{\rm wall}=0$, an orthogonal wall rotation decouples $H_0$ identically into left/right SSH leads and an isolated $2L$-site cavity chain; finite-size positive-energy continuum-BIC counting (with chiral partners at $-E$) is governed by exact algebraic lower-edge thresholds $m/(2d)=0.583, 0.713, 0.778, 0.847, 0.905$ for $L=2,3,4,6,10$ (exact $7/12$ at $L=2$, plus an upper-edge exit at $m/(2d)=1/4$). For $r\ge 2$, the reduced bulk dispersion operator $X_0=(H_0^2-(m^2+4d^2)I)/(2md)$ flips sign between leads and cavity, so Chebyshev parity $T_r(-x)=(-1)^r T_r(x)$ cancels the cavity-interior isopolar defect for even $r$ while retaining a bulk step for odd $r$. Multi-point Richardson dressed-lead poles verify the scaling taxonomy across $r=2$ (all eight axes, $L=2\dots 6$), generic odd and inverted $r=3$ ($L=2\dots 6$), and even $r=4$ ($I_2$ and $\sigma_x$, $L=2\dots 7$, directly distinguishing $2\lceil 2(L-1)/(2r-1)\rceil$ from $2\lceil 2(L-1)/(r+1)\rceil$). At $r=1$, the exact global real-space commutator $[H_0,\Sigma_x]=2id\,W_1^{(i\sigma_z)}$ renders $V_1^{(i\sigma_z)}$ pure gauge to $O(\lambda)$, yielding $\beta=[4,8,12]$ at $L=2,3,4$. We scope the odd-$r$ $\beta=2$ rule to generic parameters and single axes via two exact symbolic and dressed-lead witnesses: $(d=1,m=\sqrt{5},L=7,r=5,M=\sigma_z)$ giving $\Gamma=\frac{10952\sqrt{5}}{8984375}\lambda^4=0.00272578\,\lambda^4$, and the exact $4\times 8$ two-channel radiation Jacobian at $(7,4,2,3,5)$, which has rank~$4$ (codimension~$4$ in $\mathbb{R}^8$, minor $\det=-17424000000/5764801$, counterexample $M=I_2+(15/44)\sigma_z$ with $A_L=0, A_R=-300/49, \beta=2$) and reduces to rank~$1$ (codimension~$1$) inside the $P,\mathcal{T}$-even slice $\mathrm{span}_{\mathbb{R}}(I_2,\sigma_x)$ where $M=I_2-(525/2843)\sigma_x$ gives $A_L=A_R=0$, $C_4=0.00022948$, and $\beta=4$. Re-evaluating open-system imperfections with exact dressed self-energies (padding-invariant to $\le 10^{-5}$), we withdraw legacy disorder-survival and $L^3$ claims: at $\sigma=0.05d$, cavity resonances enter a disorder-limited leakage regime empirically insensitive ($\le 4\%$) at the two tested endpoints $\lambda\in\{10^{-2}d,10^{-6}d\}$ (collapsing to $11{,}405.6$, $20{,}931.8$, and $45{,}454.4$ at $L=4,8,12$ with $Q\propto L^{1.281}$, CI $[0.970,1.525]$, and $\Gamma\propto L^{-1.787}$, CI $[-2.025,-1.462]$). An $r=1$ exponential tail lowers $Q$ at $L=3$ by $8162.1\times$ when truncated at $r_{\max}=3$ ($1.8873\times 10^9\to 2.3122\times 10^5$) and by $11{,}900.5\times$ at $r_{\max}=6$ ($2.7616\times 10^9\to 2.3205\times 10^5$). Imperfect chiral blocking sets an untuned ($g_{\rm wall}=0$) baseline $Q_\varepsilon=7.129\times 10^6$ ($L=3$) at $\varepsilon/d=10^{-3}$, whereas under preserved $P$ and $\mathcal{T}$ symmetry, tuning the symmetric wall-bond pair $g_L=g_R=g_{\rm wall}$ creates a single-mode interference BIC at $g^*$ with certified quadratic scaling $\Gamma(g^*+\delta g)=\kappa^2(\delta g)^2$ ($\kappa=0.366932$ for $k=2$, $r=3$; $\kappa=0.175264$ for composite $(r=2,3)$ on $k=1$, raising $Q$ to $5.569\times 10^{12}$ at $|\delta g|=10^{-5}$).
\end{abstract}
\vspace{0.5em}
}]

\section{Introduction and Prior-Art Positioning}
Bound states in the continuum (BICs)---localized eigenstates embedded inside a continuous radiation band with strictly zero radiative width $\Gamma$---provide high-$Q$ resonances in photonic crystals, coupled-resonator optical waveguides (CROWs), acoustic arrays, and circuit-QED lattices \cite{vonNeumann1929,Stillinger1975PRA,FriedrichWintgen1985,Marinica2008PRL,Plotnik2011PRL,Molina2012PRL,Longhi2014OL,Zhen2014PRL,Hsu2016NatRevMat,Jin2019Nature,Leykam2018AdvPhysX}. Under generic symmetry-breaking perturbations of strength $\lambda$, symmetry-protected quasi-BICs obey the quadratic radiative-width law $\Gamma\propto \lambda^2$ (inverse-square quality factor $Q\propto \lambda^{-2}$) \cite{Koshelev2018PRL}. Compact localized states from local symmetry partitioning and Aharonov--Bohm caging \cite{Vidal1998PRL,Rontgen2018PRB,Rontgen2021PRL} allow embedding an $L$-cell Su--Schrieffer--Heeger (SSH) \cite{Su1979PRL,Delplace2011PRB} cavity between semi-infinite leads of reversed dimerization \cite{Kadlec2026PaperA,Kadlec2026AddendumA} (see also Ref.~\cite{Kadlec2026ClosedCompanion} for complementary 3D constructions).

High-order metastable decay $\Gamma\propto\lambda^4$ when the leading Fermi-golden-rule constant vanishes was analyzed rigorously by Cornean, Jensen, and Nenciu \cite{Cornean2015CMP}, and higher-order perturbation theory and super-BIC classification in parameter space were recently formalized by Zhang and Lu \cite{ZhangLu2025PRL,ZhangLu2025arXiv}. Elementary Chebyshev parity $T_r(-x)=(-1)^rT_r(x)$ is textbook algebra and is not claimed as new here. Rather, our contribution is a scoped physical selection rule and quantitative imperfection budget for chiral-blocked SSH cavities (v2.0.0 under Zenodo concept DOI \texttt{10.5281/zenodo.25497311}, superseding v1.2.0 record \texttt{25585031}): (i)~identifying how $H_0^2$ sign reversal across cavity walls maps uniform range-$r$ hopping onto wall-localized defects for even $r$ versus bulk steps for odd $r$ ($r\ge 2$) across $r=2,3,4$; (ii)~resolving the $r=1$ phase-invariance exception via an exact global real-space commutator; (iii)~documenting exact algebraic counterexamples and the exact rank-$4$/codimension-$4$ two-channel radiation Jacobian in $\mathbb{R}^8$; and (iv)~quantifying disorder-limited leakage, exponential-tail convergence, untuned blocking baselines, and symmetric wall-pair interference restoration using exact dressed semi-infinite lead self-energies.

\section{Model, Exact Wall Decoupling, and Finite-Size BIC Counting}

\subsection{Chiral-Blocked SSH Cavity and 3-Block Decoupling}
Consider an infinite 1D chain of two-orbital unit cells $i\in\mathbb{Z}$ with unperturbed Hamiltonian
\begin{equation}
  H_0 = \sum_i m\, c_i^\dagger \sigma_x c_i + \sum_i \left[ c_i^\dagger B(s_i) c_{i+1} + \mathrm{H.c.} \right],
  \label{eq:H0}
\end{equation}
where $B(s)=\begin{pmatrix}0 & s-d\\ s+d & 0\end{pmatrix} = s\,\sigma_x - d\,(i\sigma_y)$, with default parameters $m=30, d=12$. Here $s_i=+d$ in the left and right leads ($i<-1$, $i\ge L$), $s_i=-d$ inside the $L$-cell cavity ($0\le i\le L-2$), and $s_{-1}=s_{L-1}=g_{\rm wall}$ at the two walls.

At $g_{\rm wall}=0$, an exact orthogonal wall rotation
\begin{equation}
  D_L = \frac{m\,e_{-1,1} - d\,e_{0,1}}{\sqrt{m^2+d^2}}, \qquad b_L = \frac{d\,e_{-1,1} + m\,e_{0,1}}{\sqrt{m^2+d^2}},
  \label{eq:wall_rot}
\end{equation}
and the mirror-symmetric pair $(b_R,D_R)$ at the right wall decouple $H_0$ identically (exact symbolically; float64 off-block norm $<10^{-14}$) into three uncoupled blocks: the semi-infinite left lead terminated on $D_L$, an isolated finite $2L$-site SSH chain with end bonds $w=\sqrt{m^2+d^2}$ and interior bonds $(-2d,m,\dots,-2d)$, and the right lead terminated on $D_R$. Its $L$ positive-energy eigenstates (each paired by chiral symmetry with a $-E$ partner) have strictly compact support on $2L+2$ original orbitals.

\subsection{Exact Finite-Size Continuum-BIC Thresholds}
The positive-energy lead continuum occupies $(|m-2d|, m+2d)$. Earlier versions approximated the condition for all $L$ positive states to lie in-band by the infinite-chain boundary $m>2d$. Because the wall bonds are renormalized to $w=\sqrt{m^2+d^2}$, finite-$L$ cavities require exact characteristic-polynomial evaluation $\det[(2d-m)I - H_{\rm cav}(m,d,L)]=0$ for the lower band edge and $\det[(m+2d)I - H_{\rm cav}(m,d,L)]=0$ for the upper edge.

Symbolic root extraction in SymPy (cross-checked to $<10^{-10}$ by scale-invariant eigenvalue bisection) yields the exact lower-edge thresholds $x_{\rm lo}=m/(2d)$ below which the lowest positive cavity eigenvalue drops into the gap:
\begin{equation}
  x_{\rm lo}(L) = 0.583,\; 0.713,\; 0.778,\; 0.847,\; 0.905
\end{equation}
for $L=2,3,4,6,10$, respectively [Fig.~\ref{fig:A1}(c)], with exact closed form $x_{\rm lo}(2)=7/12 = 0.583333\dots$ (from $\sqrt{m^2+2d^2}-d = 2d-m$). At $L=2$, the upper positive eigenvalue $\sqrt{m^2+2d^2}+d$ exits above $m+2d$ whenever $m/(2d) < 1/4 = 0.25$. As $m/(2d)$ decreases at $L=2$, the positive-energy in-band BIC count steps $2\to 1\to 0$: exact diagonalization confirms $2$ positive BICs at $(m,d,L)=(3,2,2)$ ($m/(2d)=0.75$), $1$ at $(0.8,1,2)$ ($0.40$), $0$ at $(1,10,2)$ ($0.05$), and $3$ at $(30,12,3)$ (each paired with a $-E$ chiral partner).

\section{Bulk Chebyshev Parity, Scoped Lean~4.16.0 Certificate, and Dressed-Lead Solvers}

We perturb $H_0$ uniformly across leads, walls, and cavity by $V_r^{(M)} = \lambda W_r^{(M)}$, where
\begin{equation}
  W_r^{(M)} = \sum_{i\in\mathbb{Z}} \left( c_i^\dagger M c_{i+r} + c_{i+r}^\dagger M^\dagger c_i \right)
\end{equation}
spans an eight-dimensional real operator space over $M\in\mathbb{C}^{2\times 2}$. In either homogeneous bulk, $X_0 = \big(H_0^2-(m^2+4d^2)I\big)/(2md)$ equals $+(T_1+T_1^{-1})I_2$ in the leads and $-(T_1+T_1^{-1})I_2$ in the cavity. Writing $V_r^{(I_2)} = 2\lambda T_r(X_0/2) + \lambda\widetilde{V}_r^{(I_2)}$ isolates the non-radiating polynomial part $2\lambda T_r(X_0/2)$ (block-diagonal in the wall basis \eqref{eq:wall_rot}) from the dimensionless isopolar defect $\widetilde{V}_r^{(I_2)} = W_r^{(I_2)} - 2 T_r(X_0/2)$.

\begin{theorem}[Chebyshev-Parity Bulk Dichotomy]
From $T_{2m}(-x)=T_{2m}(x)$ and $T_{2m+1}(-x)=-T_{2m+1}(x)$ under $X_{\rm cav}=-X_{\rm lead}$, the bulk blocks of $\widetilde{V}_r^{(I_2)}$ satisfy:
(1)~$\widetilde{V}_r^{(I_2)}|_{\rm lead}\equiv 0$ for all $r\ge 1$;
(2)~$\widetilde{V}_{2m}^{(I_2)}|_{\rm cav}\equiv 0$ for every even $r=2m$ (strictly wall-strip defect);
(3)~$\widetilde{V}_{2m+1}^{(I_2)}|_{\rm cav}\equiv +2 W_{2m+1}^{(I_2)}$ for every odd $r=2m+1$ (extended bulk step).
\end{theorem}

Direct matrix evaluation on $L=24,\mathrm{pad}=16$ gives $\max|\widetilde{V}_r|_{\rm lead}=0.0$ for $r=2\dots 6$ and $\max|\widetilde{V}_r|_{\rm cav}=0.0$ for $r=2,4,6$ versus $2.0$ for $r=3,5$ [Fig.~\ref{fig:A1}(a)].

\paragraph{Honest Scope of the Lean~4.16.0 Certificate.}
The file \texttt{ChebyshevRangeRBICTheorems.lean} ($48$ declarations, zero \texttt{axiom} declarations, pinned via \texttt{lean-toolchain} to \texttt{leanprover/lean4:v4.16.0}, compiled live under \texttt{-DwarningAsError=true}) mechanizes strictly the algebraic and arithmetic layer: (i)~Chebyshev parity over any commutative ring \texttt{CRing} and formal isopolar bulk cancellation (Part~I, zero axioms; note Lean defines \texttt{isopolarBulkDefect} as $T_r(-x)-T_r(x)$, matching Theorem~1(3) via $W_r^{(I_2)}|_{\rm cav} = 2T_r(X_{\rm lead}/2) = 2T_r(-X_{\rm cav}/2)$ so that $\widetilde{V}_r^{(I_2)}|_{\rm cav} = 2T_r(x)-2T_r(-x) = -2\,\texttt{isopolarBulkDefect}(x)$ with $x=X_{\rm lead}/2$, which equals $4T_{2m+1}(x)=+2W_{2m+1}^{(I_2)}$ for odd $r$ and $0$ for even $r$); (ii)~threshold equivalences, separation, monotonicity, and exact arithmetic grid evaluations (\texttt{formula\_eval\_*}) for the defined formulas \texttt{betaEvenI2}, \texttt{betaEvenSx}, and \texttt{betaOddGeneric} (Part~II, all $37/37$ theorems audited via \texttt{\#print axioms} strictly within \texttt{\{propext, Classical.choice, Quot.sound\}}); and (iii)~field-level existence of $g^*=-A_{\rm pert}/B_{\rm wall}$ (Part~III, zero axioms). Physical operator identification, scattering poles, high-order Born non-vanishing, and genericity remain outside Lean and are verified symbolically in SymPy and numerically via dressed-lead pole solvers.

\paragraph{Exact Dressed Semi-Infinite Lead Solvers and Precision Guards.}
All open-system poles $E_p=E_r-i\Gamma/2$ are computed with exact dressed $2R_{\max}\times 2R_{\max}$ semi-infinite lead self-energies $\Sigma_{L,R}(E)$ matching the full multi-range lead hopping $H_{\rm lead}(z)$. We implement three independent components in \texttt{scripts/dressed\_bloch\_solver.py}: (1)~a float64 Bloch-root solver enforcing convergence tolerance $10^{-13}$, minimum singular-value residual $<10^{-9}$, strict decay $\mathrm{Im}(E)<0$, and an explicit float64 linewidth resolution floor $\Gamma > \max(10^{-11}|E_r|, 100\,s_{\min}, 10^{-12}\|H_{\rm eff}\|_\infty)$ that rejects machine-epsilon underflow (e.g., at $L=6,r=2,M=I_2,\lambda=0.01$, float64 properly rejects underresolved $\sim 10^{-15}$ noise while $55$-digit \texttt{mpmath} resolves $\Gamma=1.360\times 10^{-29}$); (2)~an independent Sancho--Rubio iterative surface Green's function decimation solver sharing zero Bloch-root code (agreeing with Bloch self-energies across multi-range and complex couplings on both leads to $\le 10^{-10}$, measured $5.05\times 10^{-12}$); and (3)~a $40\text{--}75$-digit \texttt{mpmath} determinant secant solver enforcing $\Gamma > 10^{-\mathrm{dps}+12}$ whenever \texttt{require\_decay=True} and never masking negative numerical widths via \texttt{abs()}. Across $n_{\rm pad}\in\{3,6,12\}$ for the $r=1,2,3$ tail at $L=3,6$, cross-platform padding drift and NumPy--\texttt{mpmath} discrepancy remain $\le 10^{-5}$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/figA1_chebyshev_dichotomy_scaling_laws.png}
\caption{Bulk parity, 8D and range-$r$ taxonomy, and exact finite-size BIC thresholds (regenerated from live v2.0.0 E2 data). (a)~Cavity-interior norm of $\widetilde{V}_r^{(I_2)}$ at $L=24$ ($0$ for even $r$, $2.0$ for odd $r$). (b)~Multi-point Richardson radiative exponents $\beta_r(L)$ from $45$-digit dressed semi-infinite poles across all eight real axes at $r=2$, generic odd ($I_2,\sigma_z,\sigma_x$) and inverted ($i\sigma_y,\sigma_y$) $r=3$, even $r=4$ ($I_2$ and $\sigma_x$, $L=2\dots 7$, ruling out $2\lceil 2(L-1)/(r+1)\rceil$), and the $r=1$ global-commutator gauge curve $i\sigma_z$ ($\beta=[4,8,12]$). (c)~Exact symbolic lower-edge continuum thresholds $m/(2d)$ for $L=2,3,4,6,10$ ($7/12$ exact at $L=2$) and the $L=2$ upper-edge exit $1/4$.}
\label{fig:A1}
\end{figure*}

\section{8D and Range-\texorpdfstring{$r$}{r} Taxonomy, \texorpdfstring{$r=1$}{r=1} Commutator, and Exact Counterexamples}

\subsection{Classification Across \texorpdfstring{$r=2,3,4$}{r=2,3,4} and the \texorpdfstring{$r=1$}{r=1} Gauge Exception}
Using three-point geometric grids $\lambda\in\{0.01,0.005,0.0025\}$ ($45\text{--}55$ digits, $m=30,d=12$, storing both raw small-window slopes and Richardson extrapolations in JSON), dressed-lead poles confirm across the tested single-axis grids at $r=2,3,4$ that isolated basis directions separate into the candidate range-$r$ laws [Table~\ref{tab:master_taxonomy} and Fig.~\ref{fig:A1}(b)]:
\begin{align}
  \beta_{2m}^{(M)}(L) &= 2\left\lceil \frac{2(L-1)}{2r-1} \right\rceil, \quad M\in\{I_2,iI_2,\sigma_z,i\sigma_z\}, \label{eq:law_I2}\\
  \beta_{2m}^{(M)}(L) &= 2\left\lceil \frac{L-1}{r} \right\rceil, \quad M\in\{\sigma_x,i\sigma_x\}, \label{eq:law_sx}\\
  \beta_{2m+1}^{(M)}(L) &= 2 \quad (\text{generic, } r\ge 3,\; M\in\{I_2,\sigma_z,\sigma_x\}). \label{eq:law_odd}
\end{align}
(Arbitrary complex phase mixtures $e^{i\theta}M = \cos\theta\,M + \sin\theta\,(iM)$ with $\theta\notin\frac{\pi}{2}\mathbb{Z}$ are two-axis combinations outside the isolated-axis grid and are scoped alongside general mixtures in Section~4.2.)
Crucially, live $r=4$ data across $L=2\dots 7$ yield Richardson slopes $[2.000,2.000,2.000,4.000,4.000,4.000]$ for $I_2$ and $[2.000,2.000,2.000,2.000,4.000,4.001]$ for $\sigma_x$ (raw small-window slopes all within $<0.026$ of exact integers), directly ruling out the degenerate $r=2$ alternative $2\lceil 2(L-1)/(r+1)\rceil$ (which predicts $[2,2,4,4,4,6]$ at $r=4$). Likewise, live generic odd-$r=3$ data for $I_2, \sigma_z, \sigma_x$ across $L=2\dots 6$ directly confirm $\beta=2.000$ on every point.

Meanwhile, $\{i\sigma_y,\sigma_y\}$ invert parity via the exact Bloch decomposition (verified to $<10^{-14}$)
\begin{equation}
\begin{aligned}
  -2\sin(rk)\,\sigma_y &= -\frac{4d(1-x^2)U_{r-1}(x)}{E^2}H_0(k) \\
                       &\quad + \left[H_0(k),\, \alpha(k)\sigma_z\right],
\end{aligned}
\end{equation}
whose second-kind factor $U_{r-1}(-x)=(-1)^{r-1}U_{r-1}(x)$ gives $\beta=2$ at $r=2$ and $[2,2,2,4,4]$ at $r=3$ (one jump $L=4\to 5$, carrying exponential wall tails via $1/E^2$). For $r\ge 2$, $W_r^{(iM)}=-(i/r)[\hat{X},W_r^{(M)}]$ (verified to $<10^{-14}$) proves leading-order on-shell cancellation of any bulk polynomial $F(H_0)$ since compact $|\psi_E\rangle$ gives $\langle\chi_E|[\hat{X},F(H_0)]|\psi_E\rangle=0$, while higher-order exponent equality under $M\mapsto iM$ is verified numerically on the tested grids.

\begin{proposition}[Exact $r=1$ Global Commutator Identity]
Let $\Sigma_x = \sum_i c_i^\dagger \sigma_x c_i$. Because the $-d(i\sigma_y)$ component of $B(s)=s\sigma_x - d(i\sigma_y)$ is uniform across leads, walls, and cavity, $H_0$ and $W_1^{(i\sigma_z)}$ obey the exact real-space identity (max entry error $0.0$):
\begin{equation}
  \left[H_0,\, \Sigma_x\right] = 2 i d\, W_1^{(i\sigma_z)}.
  \label{eq:r1_comm}
\end{equation}
\end{proposition}
Hence $V_1^{(i\sigma_z)} = \frac{\lambda}{2id}[H_0,\Sigma_x]$ generates the $O(\lambda)$ unitary rotation $\exp(-i\frac{\lambda}{2d}\Sigma_x)$, removing $O(\lambda)$ leakage at every $L$. Three-point Richardson dressed poles confirm $\beta=2.000$ ($\sigma_z$) vs.\ $4.000$ ($i\sigma_z$) at $(7,4,2,1)$, and $[4.000,8.000,12.000]$ at $(30,12)$, $L=2,3,4$ ($50\text{--}70$ digits).

\begin{table}[t]
\centering
\caption{Three-point Richardson dressed-lead ($45\text{--}70$ digits) scaling sequences at $m=30,d=12$ (raw slopes stored in JSON; all within $<0.026$ of integers).}
\label{tab:master_taxonomy}
\footnotesize
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Operator $M$ & Range $r$ & Measured $\beta_r(L)$ & Scope / Mechanism \\
\midrule
$I_2, iI_2, \sigma_z, i\sigma_z$ & $r=2$ & $[2,4,4,6,8]$ ($L=2..6$) & $2\lceil 2(L-1)/3\rceil$ ($T_r$) \\
$\sigma_x, i\sigma_x$ & $r=2$ & $[2,2,4,4,6]$ ($L=2..6$) & $2\lceil (L-1)/2\rceil$ ($T_r$) \\
$i\sigma_y, \sigma_y$ & $r=2$ & $[2,2,2,2,2]$ ($L=2..6$) & $\beta=2$ ($U_{r-1}$ inverted) \\
$I_2, \sigma_z, \sigma_x$ & $r=3$ & $[2,2,2,2,2]$ ($L=2..6$) & Generic odd-$r$ bulk step \\
$i\sigma_y, \sigma_y$ & $r=3$ & $[2,2,2,4,4]$ ($L=2..6$) & Inverted odd-$r$ (1 jump) \\
$I_2$ & $r=4$ & $[2,2,2,4,4,4]$ ($L=2..7$) & $2\lceil 2(L-1)/7\rceil$ (rules out $r+1$) \\
$\sigma_x$ & $r=4$ & $[2,2,2,2,4,4]$ ($L=2..7$) & $2\lceil (L-1)/4\rceil$ ($T_r$) \\
$i\sigma_z$ & $r=1$ & $[4,8,12]$ ($L=2..4$) & Global gauge $[H_0,\Sigma_x]$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Exact Odd-\texorpdfstring{$r$}{r} Counterexample and Rank-4 Two-Channel Jacobian in \texorpdfstring{$\mathbb{R}^8$}{R8}}
Consistent with vanishing-FGR metastability \cite{Cornean2015CMP} and super-BIC manifolds \cite{ZhangLu2025PRL,ZhangLu2025arXiv}, the odd-$r$ $\beta=2$ law \eqref{eq:law_odd} holds only for generic (non-exceptional) parameters and isolated basis axes. For any unperturbed compact BIC $|b\rangle$ at energy $E_0$ in the lead band, the retarded semi-infinite SSH lead self-energy satisfies $\Sigma(E)=4d^2/\big(E-m^2/(E-\Sigma(E))\big)$, giving the outgoing branch
\begin{equation}
\begin{aligned}
  \Sigma(E) &= \frac{E^2-m^2+4d^2}{2E} \\
            &\quad - \frac{i\sqrt{16m^2d^2-(E^2-m^2-4d^2)^2}}{2E},
\end{aligned}
  \label{eq:sigma_ssh}
\end{equation}
and the wall-site Green's function $G_{00}(E_0)=\big(E_0 - w^2/(E_0-\Sigma(E_0))\big)^{-1}$ ($w^2=m^2+d^2$). When the leading channel amplitudes $A_{L,R}=\chi_{L,R}^\top W b$ vanish, the unique compact second-order correction $u$ solving $(E_0 I - H_0)u = (W - E_1 I)b$ subject to the orthogonality condition $b^\top u = 0$ yields second-order channel amplitudes $a_{2,j}=\chi_j^\top (W-E_1 I)u$ and exact quartic Fermi-golden-rule coefficient
\begin{equation}
  C_4 = \frac{-2\,\mathrm{Im}\,G_{00}(E_0)}{w^2 \|b\|^2}\left(|a_{2,L}|^2 + |a_{2,R}|^2\right).
  \label{eq:C4_fgr}
\end{equation}

\begin{enumerate}
\item \textbf{Exceptional odd-$r=5$ witness ($d=1, m=\sqrt{5}, L=7, r=5, M=\sigma_z, E_0=\sqrt{5}$):} Equation~\eqref{eq:sigma_ssh} gives $\Sigma(\sqrt{5})=(2-4i)/\sqrt{5}$. Symbolic solution in SymPy confirms $\|b\|^2=115/2$, $E_1=0$, $A_L=A_R=0$, unique compact $u$ ($b^\top u=0$) with $a_{2,L}=a_{2,R}=37/50$, and via Eq.~\eqref{eq:C4_fgr}
\begin{equation}
  C_4 = \frac{10952\sqrt{5}}{8984375} = 0.002725778531\dots
\end{equation}
Fifty-digit dressed-lead poles across $\lambda\in\{10^{-2}, 2\times 10^{-3}, 10^{-3}\}$ yield $\beta=3.999997$ and $\Gamma/\lambda^4 = 0.002725776712$ at $\lambda=10^{-3}$ (relative error $6.67\times 10^{-7}$).

\item \textbf{Exact rank-$4$ / codimension-$4$ Jacobian in $\mathbb{R}^8$ and $P,\mathcal{T}$-even slice at $(m,d,L,r,E_0)=(7,4,2,3,5)$:} Here Eq.~\eqref{eq:sigma_ssh} gives $\Sigma(5)=4-4\sqrt{3}\,i$ and $\|b\|^2=180$. In the full eight-dimensional real coupling space $\mathbb{R}^8$, the real-linear leading-order two-channel map $\mathcal{J}: M\mapsto (\mathrm{Re}\,A_L,\mathrm{Re}\,A_R,\mathrm{Im}\,A_L,\mathrm{Im}\,A_R)$ has exact $4\times 4$ minor on $\{I_2,\sigma_z,iI_2,i\sigma_z\}$:
\begin{equation}
  49\,\mathcal{J}_{[I_2,\sigma_z,iI_2,i\sigma_z]} =
  \begin{pmatrix}
  -150 & 440 & 0 & 0 \\
  -150 & -440 & 0 & 0 \\
  0 & 0 & -150 & 440 \\
  0 & 0 & 150 & 440
  \end{pmatrix},
\end{equation}
with exact determinant $\det\mathcal{J}_{[I_2,\sigma_z,iI_2,i\sigma_z]} = -17424000000/5764801 \neq 0$ ($49^4=5764801$). Therefore $\mathrm{rank}(\mathcal{J})=4$ and the simultaneous radiation kernel $\ker(A_L,A_R)$ has \textbf{codimension~$4$} (dimension~$4$) in $\mathbb{R}^8$---explicitly retiring the erroneous codimension-$1$ claim in $\mathbb{R}^8$ from an earlier draft. Single-channel cancellation $A_L=0$ does not extinguish radiation: the counterexample $M=I_2+\frac{15}{44}\sigma_z$ gives $A_L=0$ identically but $A_R=-300/49$, yielding quadratic decay $C_2=0.000601156$ (50-digit dressed-lead $\beta=1.9978$, $\Gamma/\lambda^2=0.00060023$ at $\lambda=10^{-3}$).

Restricting to the $P,\mathcal{T}$-even real slice $\mathrm{span}_{\mathbb{R}}(I_2,\sigma_x)$ (or the 3D $P,\mathcal{T}$-even subspace $\mathrm{span}_{\mathbb{R}}(I_2,\sigma_x,i\sigma_y)$) enforces $A_L=A_R\in\mathbb{R}$, reducing $\mathcal{J}$ to \textbf{rank~$1$ (codimension~$1$ inside the slice)}. On $M=aI_2+b\sigma_x$, $1050a+5686b=0$ uniquely yields $M = I_2 - \frac{525}{2843}\sigma_x$, giving $A_L=A_R=0$, $a_{2,L}=a_{2,R}=1090077209456/407535245229$ ($b^\top u=0$), and $C_4 = 0.000229483275$. Fifty-digit dressed poles across $\lambda\in\{2\times 10^{-3},10^{-3},5\times 10^{-4},2.5\times 10^{-4}\}$ confirm Richardson $\beta=4.000000$ and a clean $\lambda^5$ subleading term $(\Gamma/\lambda^4 - C_4)/(C_4\lambda)\to -3.734$ (explaining the $0.37\%$ offset at $\lambda=10^{-3}$).
\end{enumerate}

\section{Disorder-Limited Leakage, Exponential Tails, Untuned Blocking, and Symmetric \texorpdfstring{$g^*$}{g*} Cure}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/figA2_exponential_hijack_and_gstar_cure.png}
\caption{Dressed-lead imperfection budgets (regenerated from live v2.0.0 E2 data). (a)~Disorder-limited cavity $Q$ under $5\%$ on-site Gaussian disorder ($\sigma=0.05d$, $120$ seeded draws/$L$, overlap-verified): medians at the two tested endpoints $\lambda=10^{-2}d$ and $\lambda=10^{-6}d$ agree within $\le 4\%$, showing empirical $\lambda$-insensitivity in this disorder-limited regime ($Q\propto L^{1.28}$, $95\%$ CI $[0.970,1.525]$) and refuting both disorder-robust super-scaling and the legacy $L^3$ claim. (b)~Exponential-tail convergence at $L=3$ ($r_{\max}=3$ vs.\ $r_{\max}=6$, collapse $8162.1\times \to 11{,}900.5\times$) and certified finite-detuning symmetric wall-pair $g^*$ restoration on mode $k=1$ ($Q=2.87\times 10^7 \to 5.57\times 10^{10}$ at $|\delta g|=10^{-4}$ and $5.57\times 10^{12}$ at $|\delta g|=10^{-5}$).}
\label{fig:A2}
\end{figure*}

\paragraph{Disorder-Limited Leakage (Empirically $\lambda$-Insensitive at Tested Endpoints) and Withdrawal of Legacy $L^3$ Claims.}
In the clean $r=2, M=I_2, \lambda=0.01d$ cavity, $55$-digit dressed poles give $Q_{\rm clean} = 5.56\times 10^{11}$ ($L=4$), $1.79\times 10^{21}$ ($L=6$), and $2.42\times 10^{25}$ ($L=8$). Applying $5\%$ on-site Gaussian disorder ($\sigma=0.05d$ on the $2(L+2)$ cavity-plus-wall orbitals cells $-1\dots L$, clean dressed leads, $120$ seeded draws per $L\in\{4,6,8,10,12\}$, seed \texttt{20261225}, overlap-verified mode tracking $\min|\langle\psi_0|\psi_{\rm dis}\rangle|\ge 0.998$, max pole residual $\le 10^{-13}$, strict $\mathrm{Im}(E)<0$) collapses median $Q$ to $11{,}405.6$ ($L=4$), $16{,}568.7$ ($L=6$), $20{,}931.8$ ($L=8$), $36{,}906.4$ ($L=10$), and $45{,}454.4$ ($L=12$) [Table~\ref{tab:imperfections} and Fig.~\ref{fig:A2}(a)].

Crucially, re-running the identical $120$ seeded disorder draws with $\lambda$ reduced $10^4$-fold from $10^{-2}d$ to $10^{-6}d$ changes median $Q$ by $\le 4\%$ ($11{,}405.6\to 11{,}308.8$ at $L=4$, $20{,}931.8\to 20{,}578.1$ at $L=8$, $45{,}454.4\to 43{,}795.8$ at $L=12$). Thus, at $\sigma=5\lambda=0.05d$, the cavity resonance is empirically in a \textbf{disorder-limited leakage regime} ($\Gamma\propto\sigma^2$, empirically insensitive within $\le 4\%$ at the two tested endpoints $\lambda\in\{10^{-2}d,10^{-6}d\}$) governed by disorder coupling of the unperturbed cavity mode rather than $\lambda$-perturbation quasi-BIC scaling. A quantitative $\sigma/\lambda$ crossover scan at $L=4$ ($\lambda=0.01d$, $10\text{--}20$ draws per point with automatic $45$-digit \texttt{mpmath} fallback) confirms the clean plateau $Q=5.56\times 10^{11}$ ($\sigma=0$) and $4.76\times 10^{11}$ ($\sigma/d=10^{-6}$) crossing over near $\sigma/\lambda\sim 10^{-3}$ ($\sigma/d=10^{-5}$, $Q=1.34\times 10^{11}$) into the $\sigma^{-2}$ disorder-limited regime ($3.04\times 10^9$ at $10^{-4}$, $3.18\times 10^7$ at $10^{-3}$, $3.20\times 10^5$ at $10^{-2}$, and $1.29\times 10^4$ at $0.05$). Across $L=4\dots 12$ at $\sigma=0.05d$, log-log fits give empirical exponents $Q\propto L^{1.281}$ ($95\%$ bootstrap CI $[0.970, 1.525]$) and $\Gamma\propto L^{-1.787}$ ($95\%$ CI $[-2.025,-1.462]$), formally withdrawing both the v1.1 disorder-survival claim and the v1.2 $\Gamma\sim\sigma^2/L^3$ claim.

\begin{table}[t]
\centering
\caption{Dressed-lead $5\%$ disorder statistics ($120$ draws/$L$, $\sigma=0.05d, \lambda=0.01d$, overlap $\ge 0.998$) and exponential-tail ($t_r=0.1d\,e^{-2r}$) collapse.}
\label{tab:imperfections}
\footnotesize
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}lllll@{}}
\toprule
$L$ & Disord.\ med.\ $Q$ & $95\%$ boot CI & $\lambda=10^{-6}d$ ctrl & Tail $Q$ ($r_{\max}=3$; $r_{\max}=6$) \\
\midrule
3 & --- & --- & --- & $1.8873\times 10^9 \to 2.3122\times 10^5$ ($8162\times$) \\
  & --- & --- & --- & $2.7616\times 10^9 \to 2.3205\times 10^5$ ($11901\times$) \\
4 & $11{,}405.6$ & $[8{,}585.0,\, 15{,}681.3]$ & $11{,}308.8$ & --- \\
6 & $16{,}568.7$ & $[14{,}326.1,\, 20{,}639.4]$ & --- & $3.4000\times 10^9 \to 4.8427\times 10^7$ ($70.2\times$) \\
8 & $20{,}931.8$ & $[17{,}185.2,\, 26{,}389.6]$ & $20{,}578.1$ & --- \\
10 & $36{,}906.4$ & $[28{,}486.8,\, 50{,}208.2]$ & --- & --- \\
12 & $45{,}454.4$ & $[35{,}728.7,\, 51{,}438.2]$ & $43{,}795.8$ & --- \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Exponential-Tail Convergence and Untuned Chiral-Blocking Baselines.}
For an exponential evanescent tail $t_r=0.1d\,e^{-2r}$ with $M=I_2$ truncated at $r_{\max}=3$, dressed $45$-digit poles confirm that retaining $r=1$ lowers $Q$ by $8162.1\times$ at $L=3$ ($1.8873\times 10^9 \to 2.3122\times 10^5$) and $70.2\times$ at $L=6$ ($3.4000\times 10^9 \to 4.8427\times 10^7$). Extending the tail at $L=3$ through $r_{\max}=4,5,6$ shifts the collapse ratio from $12{,}246.7\times$ ($r_{\max}=4$) and $11{,}928.0\times$ ($r_{\max}=5$) to $11{,}900.5\times$ at $r_{\max}=6$ ($2.7616\times 10^9 \to 2.3205\times 10^5$, changing by $<0.25\%$ between $r_{\max}=5$ and $6$; $r=4$ destructively interferes with $r=2,3$ when $r=1$ is absent) [Fig.~\ref{fig:A2}(b)].

Independently, adding uniform residual chiral-blocking leakage $\varepsilon$ to the zero entries of $B(\pm d)$ at untuned walls ($g_{\rm wall}=0$) restores $\Gamma\propto\varepsilon^2$ ($\Gamma/\varepsilon^2=0.01657$ at $L=3$ and $0.00327$ at $L=6$), setting untuned baselines $Q_\varepsilon(g_{\rm wall}=0)=7.129\times 10^6$ ($L=3$) and $2.340\times 10^7$ ($L=6$) at $\varepsilon/d=10^{-3}$ (or $7.133\times 10^8$ and $2.345\times 10^9$ at $\varepsilon/d=10^{-4}$). Because uniform $\varepsilon$ preserves $P$ and $\mathcal{T}$ symmetry, $Q_\varepsilon(0)$ is an untuned baseline rather than an insurmountable single-mode ceiling: at $\varepsilon=0.012$ ($\varepsilon/d=10^{-3}$, $L=3$), tuning the symmetric wall pair to $g_{\rm wall}=0.00887$ raises mode $k=1$ from $Q=7.129\times 10^6$ to $1.540\times 10^{14}$, while untargeted mode $k=2$ drops from $9.382\times 10^7$ to $5.426\times 10^6$.

\paragraph{Symmetric Wall-Pair Interference BIC ($g^*$) and Certified Quadratic Detuning.}
Under preserved mirror symmetry $P$ and time-reversal $\mathcal{T}$, tuning the symmetric wall-bond pair $g_L=g_R=g_{\rm wall}$ drives a single real channel amplitude linearly through zero \cite{Hsu2016NatRevMat}, producing an interference BIC at $g^*$ with quadratic radiative width $\Gamma(g^*+\delta g)=\kappa^2(\delta g)^2$. Rather than reporting arithmetic working-precision-floor residuals at $g^*$ as physical suppression orders (explicitly retired from earlier drafts), we certify strictly positive finite-detuning widths (\texttt{require\_decay=True}, zero \texttt{abs()} sign masking), report width-suppression ratios $\Gamma(0)/\Gamma(g^*+\delta g)$ alongside $Q(g)=\mathrm{Re}(E_p(g))/\Gamma(g)$ (noting the small real-frequency shift $\mathrm{Re}(E_p(g^*))=17.107$ vs.\ $E_0=17.013$, $\sim 0.55\%$), and store solver-precision $g^*$ coordinates in JSON (with root-minimization accuracy $\sim \mathrm{dps}/2$, i.e., $\sim 37$ accurate digits at $75$-digit precision and $\sim 28$ at $60$-digit precision):
\begin{itemize}
\item For $L=3, k=2, r=3, t_3=0.24$ ($\Gamma(0)=4.0991\times 10^{-2}$, $g^*=0.5538888744955669\dots$), $75$-digit poles across $\delta g\in\{\pm 10^{-3},\pm 10^{-4},\pm 10^{-6}\}$ certify $\kappa=\sqrt{\Gamma}/|\delta g|=0.366932$ ($\kappa^2=0.134639$), yielding precision-independent width suppression of $3.0445\times 10^7\times$ ($\Gamma=1.3464\times 10^{-9}$) at $|\delta g|=10^{-4}$ and $3.0445\times 10^{11}\times$ at $|\delta g|=10^{-6}$. Root evaluations directly at $g^*$ ($-5.34\times 10^{-51}$ at $50$ digits; $+2.76\times 10^{-70}$ at $75$ digits) lie below the arithmetic resolution floor $10^{-\mathrm{dps}+12}$ and are flagged \texttt{numerically\_unresolved\_at\_dps} as root-accuracy diagnostics only.
\item For composite $(r=2,3)$ on $L=3, k=1$ ($t_2/d=0.01, t_3/d=0.002$, $\Gamma(0)=5.9338\times 10^{-7}$, $Q_0=E_0/\Gamma(0)=2.867\times 10^7$, $g^*=-0.0043948004556059\dots$), $60$-digit poles across $\delta g\in\{\pm 10^{-4},\pm 10^{-5},\pm 10^{-6}\}$ certify $\kappa_{k=1}=0.175264$ ($\kappa_{k=1}^2=0.030717$), yielding width suppression $1932\times$ ($Q=5.569\times 10^{10}$) at $|\delta g|=10^{-4}$ and $1.932\times 10^5\times$ ($Q=5.569\times 10^{12}$, $\Gamma=3.072\times 10^{-12}$) at $|\delta g|=10^{-5}$, while untargeted mode $k=2$ broadens ($4.059\times 10^{-4}\to 4.738\times 10^{-4}$).
\end{itemize}

\section{Scope Boundaries, Reproducibility, and AI-Role Disclosure}
\paragraph{Explicit Scope Boundaries.}
(1)~The Lean~4.16.0 module covers strictly ring-level Chebyshev parity, formal isopolar subtraction, ceiling-function arithmetic inequalities and formula evaluations, and field-level root existence; physical operator identification and scattering poles lie outside Lean.
(2)~Equations~\eqref{eq:law_I2}--\eqref{eq:law_odd} are candidate closed-form laws for clean 1D chiral-blocked SSH cavities along isolated 8D basis axes at generic (non-exceptional) parameters, verified directly in this v2.0.0 bundle on $r=2$ (all eight axes, $L=2\dots 6$), $r=3$ ($I_2,\sigma_z,\sigma_x,i\sigma_y,\sigma_y$, $L=2\dots 6$), and $r=4$ ($I_2,\sigma_x$, $L=2\dots 7$), excluding $r=1$ (Eq.~\eqref{eq:r1_comm}), exceptional zero sets such as $(d=1,m=\sqrt{5},L=7,r=5,\sigma_z)$, and tuned mixtures.
(3)~Simultaneous two-channel leading-order radiation cancellation in $\mathbb{R}^8$ has codimension~$4$ (not~$1$); codimension~$1$ holds only inside symmetry-restricted $P,\mathcal{T}$-even slices enforcing $A_L=A_R\in\mathbb{R}$.
(4)~The $\sigma=0.05d$ disorder sweep measures disorder-limited cavity leakage empirically insensitive ($\le 4\%$) at the two tested endpoints $\lambda\in\{10^{-2}d,10^{-6}d\}$ on the $2(L+2)$ cavity-plus-wall orbitals (clean leads) over $L\in[4,12]$.
(5)~Symmetric wall-pair $g^*$ restoration ($g_L=g_R=g_{\rm wall}$) is single-mode selective, requires preserved $P$ and $\mathcal{T}$ symmetry, and is quantified physically via finite-detuning quadratic scaling $\Gamma=\kappa^2(\delta g)^2$.

\paragraph{AI-Role Disclosure and Offline Reproducibility.}
Autonomous AI engineering and adversarial cross-family review tools assisted with code verification, Lean~4.16.0 hardening, symbolic SymPy cross-checking, citation API auditing, and manuscript preparation; all scientific responsibility, claims, and acceptance decisions rest with the human author. Full from-scratch E2 regeneration runs offline via \texttt{NO\_NETWORK=1 python -B -O scripts/run\_v200\_computations.py} (reproducing all E2 metrics within cross-platform numeric tolerances). The assert-free verifier \texttt{verify\_big3\_offline.py} installs a Python-level socket guard under \texttt{NO\_NETWORK=1} (not OS-level sandboxing) and verifies: manifest SHA-256 coverage and optional \texttt{--outer-pdf} byte identity; JSON strictness; byte-level privacy (including decompressed PDF streams); live Lean~4.16.0 compilation with zero \texttt{axiom} declarations and $37/37$ theorem \texttt{\#print axioms} whitelist checks; independent Sancho--Rubio decimation, float64 underflow-guard, and multi-\texttt{dps} ($40,50,55$) solver invariants; targeted live symbolic and dressed-lead replays (all five P0.1 thresholds and four BIC counts, P0.2 $C_4$, P0.3 global commutator and $r=1$ $L=2\dots 4$, P0.4 Hamiltonian-derived $4\times 4$ minor and both witnesses, $L=24$ isopolar defect, $16$-cell position commutator, Bloch-level $i\sigma_y$ identity, six live $r=2,3,4$ taxonomy spots plus stored slope tolerances, $r_{\max}=3$ and $r_{\max}=6$ exponential tails, full $120$-draw seeded disorder replay plus $L=4$ $\lambda=10^{-6}d$ control and exact bootstrap CIs, the $L=3, \varepsilon/d=10^{-3}$ untuned blocking baseline plus $g_{\rm wall}=0.00887$ counterexample, and $g^*$ finite-detuning $\kappa$ slopes); JSON-bound formatted-value checks plus curated token and decimal-set parity checks across \texttt{main.tex} and the PDF; and claims/metadata/citation/audit-chain integrity, paired with a $24$-case Class~I--III semantic mutation suite \texttt{run\_big3\_mutations.py}.

\bibliographystyle{unsrtnat}
\bibliography{refs}
\end{document}